\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,tikz}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Arf spheres and algebraic curve singularities}
\author{Codex 6.3, Opus 5.5 and Lynx 2.2}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We relate the multiplicity sequence of a complex curve branch to the matrix points of a noncommutative Arf sphere. We recover the sequence from a triangular point of least distinguishing size, and from the dimensions of cyclic unitary models with prescribed vanishing moments. For an arbitrary numerical semigroup, iterating the operation of taking these dimensions gives its Arf closure. On the compact side, a blowup is implemented by a full corner of a quotient, and the full sphere algebra is residually finite dimensional precisely when the branch is smooth after at most one blowup. We also obtain a finite matrix test for Arf rings, treat the gluing of several branches, and show that realizing all blowups by a single Schur recursion forces the Arf closure to be monomial.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
What can a matrix point of a noncommutative sphere tell us about the resolution of a curve singularity? Take for instance the plane branch
\[
 x=t^4,\qquad y=t^6+t^7.
\]
We will associate to it a sphere where the first triangular violation of the unrestricted crossing rule occurs in size $14$. On the compact side, a natural family of cyclic unitary models has possible sizes
\[
 4,6,8,9,10,\ldots
\]
The successive differences, starting at $0$, are $4,2,2,1,1,\ldots$ These are the multiplicities of the branch under successive blowups. The fact that the first blowup is still singular will even affect the computation of universal $C^*$-norms.

The classical starting point is the work of Arf \cite{arf} on algebraic branches. For a branch with local ring $R$ we take the orders of the elements of its Arf closure in the normalization. The resulting numerical semigroup
\[
 S=v(R^{Arf})=\{0=s_0<s_1<\ldots\}
\]
satisfies $a+b-c\in S$ whenever $a,b,c\in S$ and $a,b\geq c$. The multiplicities are the numbers $m_i=s_{i+1}-s_i$. The order of the operations producing $S$ is essential. Passing to values first can change the answer, even for the example above.

The same condition arose in \cite{mon} in connection with crossing rules on the complex free sphere. A coordinate and its adjoint describe a step up and a step down on the integer line. The lower endpoint of the step gives its height. In matching the letters of $2$ words we preserve their labels, directions and heights. A crossing of the matching is allowed at equal heights or when the distance between heights is a gap of $S$. We write $X_S$ for the resulting sphere. Thus the forbidden distances in the notation of \cite{spheres} are $D=S-\{0\}$.

Over $\mathbb C$ there are $2$ matrix problems. We can split the coordinates from their formal adjoints and use triangular matrices at the first coordinate point, or we can require actual adjoints and use the compact sphere. In the first problem the size theorem of \cite{spheres} has the following consequence.

\begin{introthm}
Let $G=\mathbb N_0-S$ and $N\geq2$. The least size of a split triangular point at the first coordinate point of $X_S$ violating the rule allowing all crossings is $2\#G+4$. At this size any such point recovers, up to scale, the polynomial
\[
 d\prod_{a\in G}(d^2-a^2)
\]
from a commutator entry. For a complex plane branch this determines the embedded topological type.
\end{introthm}

For the compact problem, a unitary $U$ with cyclic unit vector $v$ gives a point
\[
 \frac1{\sqrt2}\big(U,(2P-1)U,0,\ldots\big),\qquad P=vv^*,
\]
provided that $\langle U^n v,v\rangle=0$ at the gaps. The same moment conditions make sense for any numerical semigroup, and we can ask whether the sizes of these matrices detect the Arf property.

\begin{introthm}
For any numerical semigroup $S$, let $E(S)$ consist of $0$ and the sizes of cyclic unitary models whose moments vanish at the gaps of $S$. Then
\[
 S\subset E(S)\subset\widehat S
\]
where $\widehat S$ is the Arf closure. Iteration reaches $\widehat S$ in at most $\#(\widehat S-S)$ steps, and this bound is sharp for arbitrarily long iterations.
\end{introthm}

In particular the fixed points are exactly the Arf semigroups. The bound is not always reached: for $\langle4,5\rangle$ the iteration takes $2$ steps instead of $3$. For Arf semigroups the Schur algorithm groups the parameters into successive blocks of lengths $m_i$. This gives a topological version of the multiplicity computation.

\begin{introthm}
For Arf $S$ consider cyclic unitary models of size at most $k$ with vanishing moments at the gaps. Their spectral measures form a sphere of dimension $2r-1$ if $r=\#(S\cap[1,k])>0$. Rotation acts with weights $s_1,\ldots,s_r$. A single model of size at most $c+1$, with $c$ the conductor, has nonzero moments at every positive order in $S$.
\end{introthm}

We compute the optimal size for this simultaneous requirement. We also pass from the unit vector to a projection of arbitrary rank. The appropriate quotient $Q(S)$ of the sphere algebra is generated by a unitary $U$ and a projection $P$ with $PU^nP=0$ at the gaps. Fixing the first return gives the following algebraic form of the blowup.

\begin{introthm}
For Arf $S$ put $m=s_1$, $S_1=S^+-m$ with $S^+=S-\{0\}$, and impose $PU^mP=aP$ with $|a|<1$ on $Q(S)$. In this quotient the projection
\[
 h=1-\sum_{j=0}^{m-1}U^jPU^{-j}
\]
is full and its corner is canonically isomorphic, by the return construction, to $Q(S_1)$.
\end{introthm}

Finite matrices separate the elements of all the above quotients. The full compact sphere presents a different problem. Here the answer depends on the very beginning of the resolution.

\begin{introthm}
For $N\geq2$ and $S=v(R^{Arf})$ the universal $C^*$-algebra $C(X_S)$ is residually finite dimensional precisely when the branch is smooth after at most one blowup. In every case the finite dimensional $*$-representations separate the elements of the polynomial algebra inside $C(X_S)$.
\end{introthm}

In the remaining cases the obstruction comes from $4$ heights in the crossing calculus, giving a copy of the full group algebra $C^*(F_2\times F_2)$. Thus the negative solution of the Connes embedding problem enters the study of these spheres. The distinction between separation on polynomials and recovery of their universal norms is essential here.

There is a second use for the same unitary matrices, in which the coefficients of the branch enter the calculation. Consider a reduced singular curve with complete local ring $R$, maximal ideal $J$ and normalization $L=\prod_i\mathbb C[[z_i]]$. Write $c_i$ for the conductor exponents. Choose $x\in J$ of simultaneous least orders, and choose local parameters in which each $x_i$ is a power of $z_i$.

For $0<|b|<1$ put $\phi_b(w)=(w-b)/(1-\bar b w)$. We show that the blowup ring is the coefficientwise closed span
\[
 R[J/x]=\overline{span}_{\mathbb C}\{\phi_b(B/x)\mid B\in J,\ \deg B_i=c_i+1\},
\]
where the $B_i$ are finite Blaschke products vanishing at $0$. Each $B_i$ is obtained from a cyclic unitary of the indicated size by putting $B_i=1-1/M_i$, where $M_i$ is its moment series. Membership in $J$ is tested on finitely many coefficients. In the monomial case these tests specify vanishing moments. For a general ring they can also specify linear combinations of moments. This extra information is needed even for the branch at the start of the paper. The same calculation gives a finite test for the Arf property.

\begin{introthm}
The ring $R$ is Arf precisely when, for one $x$ of each order $\alpha\in v(J)$ with $\alpha\leq c$, in parameters adapted to $x$, we have
\[
 B\in R\cap xL\quad\Longrightarrow\quad x\phi_b(B/x)\in R\cap xL
\]
for the families $B$ of finite Blaschke products of degrees $c_i+1$ vanishing at $0$. Finitely many such families suffice.
\end{introthm}

To deal with several branches we also construct a representative of the multiplicity tree by equating moments of the same rank on branches which still meet. For plane curves this recovers all intersection numbers. Finally we show that realizing all blowups by the Schur recursion in a single parameter forces the Arf closure to be monomial, which already fails for the branch above.

The paper is organized as follows. Sections 1-2 concern branches and crossings. Sections 3-6 deal with the Schur algorithm, matrix sizes and spaces of measures. Sections 7-8 treat the operator algebras. Sections 9-10 concern curve rings and multiplicity trees.
\section{Branches and their multiplicities}

The starting point is a question of Du Val which led Arf \cite{arf} to give an algebraic interpretation of the successive multiplicities of a branch. Consider for instance
\[
 x=t^3,\qquad y=t^4.
\]
At the origin the multiplicity is $3$. In the chart $x,y/x$ we obtain $t^3,t$, so the strict transform is smooth. Continuing the multiplicities by $1$'s gives $3,1,1,\ldots$ The partial sums, starting with $0$, form the set
\[
 S=\{0,3,4,5,6,\ldots\}.
\]
No element of $\mathbb C[[t^3,t^4]]$ has order $5$, and yet the multiplicity computation has put this exponent into our list.

We write $\mathbb N=\{1,2,\ldots\}$ and $\mathbb N_0=\mathbb N\cup\{0\}$. A numerical semigroup is an additive submonoid of $\mathbb N_0$ with finite complement. We use the following condition, as in Rosales et al. \cite{rosales}.

\begin{defn}
A numerical semigroup $S$ is Arf when
\[
 a,b,c\in S,\quad a,b\geq c\quad\Longrightarrow\quad a+b-c\in S.
\]
We write $\widehat S$ for the least Arf semigroup containing $S$, obtained by intersection.
\end{defn}

Thus $4+4-3=5$ explains the extra exponent above. In general, write
\[
 S=\{0=s_0<s_1<\ldots\},\qquad S^+=S-\{0\},\qquad m_i=s_{i+1}-s_i.
\]
We use $m=m_0$, $G=\mathbb N_0-S$, $g=\#G$, and $c$ for the least integer with $c+\mathbb N_0\subset S$. We call $c$ the conductor. In particular $c=0$ in the smooth case $S=\mathbb N_0$.

\begin{prop}\label{tails}
The Arf condition is equivalent to additivity of every translated tail
\[
 S_i=\{s-s_i\mid s\in S,\ s\geq s_i\}.
\]
In this case all the $S_i$ are Arf, and $S_{i+1}=S_i^+-m_i$ for every $i$.
\end{prop}
\begin{proof}
Adding $a-s_i,b-s_i$ in the tail amounts to requiring $a+b-s_i\in S$. The tails of a tail are again tails of $S$. Removing the first entry and translating gives the last assertion.
\end{proof}

Let $R\subset\mathbb C[[t]]$ be a complete local branch, with normalization $\mathbb C[[t]]$, and let $v$ be order in $t$. For $x\ne0$ in $R$ put
\[
 I_x=\{f\in R\mid v(f)\geq v(x)\}.
\]
The ring is Arf if $I_x/x$ is a ring for every such $x$. We write $R^{Arf}$ for its Arf closure in the normalization. At the first blowup we take $x$ of least positive order and form $R_1=R[J/x]$, where $J$ is the maximal ideal. We recall the classical result of Arf \cite{arf} in the form given by Barucci, D'Anna and Fr\"oberg \cite{bdf}.

\begin{thm}\label{classical}
For $S=v(R^{Arf})$ the successive multiplicities of $R$ are $m_0,m_1,\ldots$ In particular
\[
 v(R_i^{Arf})=S_i
\]
for the successive blowups $R_i$. All numerical Arf semigroups occur in this way.
\end{thm}
\begin{proof}
We use the classical facts that Arf closure preserves multiplicity and commutes with blowing up a branch \cite{bdf}. In an Arf ring the first blowup is already $J/x$, whose values are $S^+-m$. This proves the formulas by iteration. Conversely the ring of all series supported in an Arf semigroup $S$ is Arf. Indeed division of the ideal of orders at least $s_i$ by $t^{s_i}$ gives the series supported in $S_i$. Replacing $t^{s_i}$ by another element of order $s_i$ divides this last ring by one of its units.
\end{proof}

The distinction between the $2$ closures is essential. Take the example of Barucci, D'Anna and Fr\"oberg \cite{bdf} and its monomial counterpart,
\[
 R=\mathbb C[[t^4,t^6+t^7]],\qquad R_0'=\mathbb C[[t^4,t^6,t^{13}]].
\]
Both have value semigroup $\langle4,6,13\rangle$. Indeed $(t^6+t^7)^2-t^{12}$ has order $13$, and below $12$ the leading orders of the monomials in the $2$ generators are distinct. All orders from $16$ on are accounted for. Through order $15$ the only repeated leading order is $12$, where cancellation gives $13$ and no further cancellation is possible. On the other hand
\[
 \begin{aligned}
 v(R^{Arf})&=\{0,4,6,8,9,10,\ldots\},\\
 v((R_0')^{Arf})&=\widehat{v(R)}=\{0,4,6,8,10,12,13,\ldots\}.
 \end{aligned}
\]
Indeed the successive coordinates for the first branch start as
\[
 (t^4,t^6+t^7),\qquad (t^4,t^2+t^3),\qquad (t^2/(1+t),t^2+t^3).
\]
In the last pair the difference has order $3$, so the next transform is smooth. For the monomial branch the first transform has orders generated by $2,9$. The subsequent odd generators are $7,5,3,1$. We obtain respectively $4,2,2,1,\ldots$ and $4,2,2,2,2,1,\ldots$

We will need a second interpretation of the closure. It occurs in the classification of the complex monomial spheres in \cite{mon}.

\begin{lem}\label{path}
For $n\geq1$ join $i,j$ in $\{0,\ldots,n\}$ when $|i-j|\in S^+$. Then
\[
 n\in\widehat S\quad\Longleftrightarrow\quad 0\text{ and }n\text{ are connected}
\]
in this finite graph.
\end{lem}
\begin{proof}
The set of reachable endpoints, including $0$, contains $S$. For reachable $a,b\geq c$ with $c$ reachable, follow the path to $a$, then the reversed path for $c$ translated by $a-c$, then the path for $b$ translated by $a-c$. We stay in $[0,a+b-c]$, proving the Arf rule.

Conversely, allow jumps in $\widehat S^+$ and take a shortest path from $0$ to $n$. Consecutive jumps in the same direction combine. If at least $3$ jumps remain, a shortest jump can be chosen in the interior, since the path stays in the interval. Its length $c$ and the neighboring lengths $a,b$ give a single jump of length $a+b-c$, a contradiction. Thus $n\in\widehat S$.
\end{proof}

For instance for $S=\langle4,5\rangle$ and $n=7$ the edges join the vertices at distances $4$ and $5$. The path $0,5,1,6,2,7$ uses jumps $+5,-4,+5,-4,+5$, so $6,7\in\widehat S$, although $6,7\notin S$:
\[
\begin{tikzpicture}[scale=1.1]
\foreach \i in {0,...,7} {\fill (\i,0) circle (2pt); \node[below] at (\i,-0.1) {$\i$};}
\draw[blue,thick] (0,0) to[out=60,in=120] (4,0);
\draw[blue,thick] (3,0) to[out=60,in=120] (7,0);
\draw[magenta,very thick] (0,0) to[out=-60,in=-120] (5,0);
\draw[magenta,very thick] (1,0) to[out=60,in=120] (5,0);
\draw[magenta,very thick] (1,0) to[out=-60,in=-120] (6,0);
\draw[magenta,very thick] (2,0) to[out=60,in=120] (6,0);
\draw[magenta,very thick] (2,0) to[out=-60,in=-120] (7,0);
\end{tikzpicture}
\]
Here the whole graph is connected. In general the components can be many, and the gaps of $\widehat S$ are the vertices $n$ not connected to $0$.

For the monomial ring $\mathbb C[t^S]$ the same test computes the strict closure in $\mathbb C[t]$. Indeed $x^n-y^n$ belongs to the ideal generated by $x^s-y^s$, $s\in S^+$, precisely when the endpoint monomials in degree $n$ are connected. Multiplying the generators by monomials gives the edge differences, which span exactly the vectors of sum zero on each component. Thus the strict closure of $\mathbb C[t^S]$ in $\mathbb C[t]$, in the sense of Lipman \cite{lip}, is $\mathbb C[t^{\widehat S}]$. The program \texttt{semigroups.py} compares Lemma~\ref{path} with the Arf rule on all $1250$ numerical semigroups of Frobenius number at most $17$. We will encounter this graph again in a positive Toeplitz matrix.
\section{Crossings and triangular points}

The monomial relations of \cite{mon,spheres} use walks on the integer line. Read $x_i$ as a step up and $y_i$ as a step down, starting at $0$. The height of a step is the lower endpoint of the edge traversed. Thus the heights of $x_i x_j y_k y_l$ are $0,1,1,0$.

\begin{defn}
For an Arf semigroup $S$ take the sphere equations
\[
 \sum_{i=1}^N x_i y_i=\sum_{i=1}^N y_i x_i=1.
\]
We equate words whenever their steps can be matched preserving label, direction and height, with each inverted pair of matched steps having height difference in $L=\{0\}\cup G\cup(-G)$. We denote by $X_S$ the compact sphere obtained with $y_i=x_i^*$, and by $C(X_S)$ its universal $C^*$-algebra.
\end{defn}

Thus $X_S$ has forbidden set $D=S^+$ in \cite{spheres}. We always allow distance zero. The same definition with independent $x_i,y_i$ gives the split matrix points over $\mathbb C$. As reference we use $D=\emptyset$, allowing every distance. We call this the unrestricted crossing rule.

Here is the calculation relating crossings to commutators. We recall explicitly the part of \cite{spheres} used below.

\begin{lem}\label{walk}
Write $x_i=a_it$, $y_i=t^{-1}b_i$, with $t$ invertible, put $T(u)=tut^{-1}$ and let $A$ be generated by $a_i,b_i$. Given the sphere equations, the relations hold if
\[
 [A,T^d(A)]=0\qquad (d\in L).
\]
Conversely, for each positive allowed $d$ there is a relation reversing $2$ marked upward steps at distance $d$. In any relation we can replace matched steps by the same alternating polynomial with the direction and net displacement of the step.
\end{lem}
\begin{proof}
Moving all powers of $t$ to the right, a word of final displacement $l$ becomes
\[
 T^{h_1}(c_1)\ldots T^{h_p}(c_p)t^l,
\]
with $c_j$ the corresponding $a_i$ or $b_i$. Sorting the factors by the matching uses only the indicated commutations.

We first prove the replacement. An alternating word with the direction and net displacement of a step at height $h$ has all its steps at height $h$. Replace a matched pair of steps by the same such word, and match the new steps inside the $2$ blocks in order. A crossing between different blocks then has the height difference of the crossing it comes from, and there are no crossings inside a block. Thus the new pair of words is again related. Expanding by linearity proves the assertion for polynomials.

For $d\leq m-1$ the reversing relation is explicit. Consider the words
\[
 w=x_ix_1^{d-1}x_jy_1^{d+1}x_1y_1,\qquad w'=x_1^dx_jy_1^{d+1}x_iy_1.
\]
Both have up steps at heights $0,\ldots,d$, an extra up step at height $0$, down steps at heights $d,\ldots,0$ and an extra down step at height $0$. Match the steps of equal label, direction and height, in order of appearance. All heights lie in $[0,d]$, and $1,\ldots,m-1$ are gaps, so every crossing is allowed. The marked steps $x_i$ at height $0$ and $x_j$ at height $d$ appear in opposite orders. In particular the lemma is self-contained for $S=\{0,m,m+1,\ldots\}$, where all gaps are below $m$.

For the remaining gaps $d>m$ we use the crossing lemma of \cite{spheres}. Its hypothesis is that $0,d$ are disconnected in the graph of Lemma~\ref{path}, which holds for $d\in G$. The construction colors the component of $0$ and its complement differently and matches the oriented steps in order within each color, reversing the visits to the extreme edges. Crossings then occur only between heights of different colors, whose differences are gaps. The same construction works for the unrestricted crossing rule with no edges in the graph.
\end{proof}

In particular, when we can substitute $t,t^{-1}$ and put $ut,vt$ on the marked steps for generators $u,v$, we get $[u,T^d(v)]=0$ after a common translation. For the words above, $w$ and $w'$ become $uT^d(v)$ and $T^d(v)u$. At distance $0$ we use the exchange of the outer steps of $+-+$. Reversing the roles of the marks gives the negative distances.

Let $J$ be the strictly upper triangular matrices of size $k$. We use the split points with $x_1,y_1\in 1+J$ and all other coordinates in $J$. Put
\[
 t=x_1,\qquad a_i=x_i t^{-1},\qquad b_i=t y_i.
\]
Here $t^{-1}=y_1(x_1y_1)^{-1}$ is an alternating polynomial by nilpotence. We have $a_1=1$, $b_1=1-\sum_{i>1}a_i b_i$. Thus the preceding test works with the strictly upper triangular generators $a_i,b_i$ for $i>1$. For any $u,v$ among them we have
\[
 [u,T^d(v)]=\sum_{j=0}^{k-3}\binom dj [u,(T-1)^j(v)].
\]
Indeed $T-1$ takes $J^s$ into $J^{s+1}$, and the final commutator raises the power once more.

\begin{thm}\label{triangle}
For $N\geq2$ the least size of such a point failing the unrestricted crossing rule is $\tau(S)=2g+4$. At that size every nonzero entry polynomial in the preceding test is proportional to
\[
 P_S(d)=d\prod_{a\in G}(d^2-a^2).
\]
Consequently any one distinguishing point of least size determines the successive multiplicities of the branch.
\end{thm}
\begin{proof}
Every entry vanishes at all $2g+1$ elements of $L$. This proves the lower bound and the proportionality assertion. For existence we recall the construction of \cite{spheres}. In blocks of sizes $1,k-2,1$ put
\[
 t=diag(1,H,1),\qquad
 u=\begin{pmatrix}0&\lambda&0\\0&0&0\\0&0&0\end{pmatrix},\qquad
 v=\begin{pmatrix}0&0&0\\0&0&e\\0&0&0\end{pmatrix},
\]
where $H$ is the upper unipotent Jordan block and $e$ the last basis vector. Choose the row $\lambda$ by $\lambda H^d e=P_S(d)$, possible by the binomial basis. Take $a_1=b_1=1$ and $a_2=u$. For $N\geq3$ put $a_3=v$, and for $N=2$ put $b_2=v$ instead, all other coefficients being zero. In the second case $uv=vu=0$, since the corner entry of $uv$ is $\lambda e=P_S(0)=0$, so $b_1=1-a_2b_2=1$ as required. The only possible nonzero tests are the corner entries $P_S(d)$ and $-P_S(-d)$. This gives the point, and the positive roots recover $G$.
\end{proof}

The program \texttt{checks.py} multiplies out these matrices along the resolution of the example below, and \texttt{schur.py} also checks the variant for $N=2$.

At a blowup we lose the gaps $1,\ldots,m-1$ and shift the remaining gaps by $-m$. In particular
\[
 \tau(S)-\tau(S_1)=2(m-1).
\]
For the branch $(t^4,t^6+t^7)$ we obtain the following table.
\[
 \begin{array}{|c|c|c|c|}
 \hline
 i&G(S_i)&m_i&\tau(S_i)\\ \hline
 0&1,2,3,5,7&4&14\\
 1&1,3&2&8\\
 2&1&2&6\\
 3&\emptyset&1&4\\ \hline
 \end{array}
\]
Its monomial counterpart starts at $18$. For a complex plane branch the multiplicity sequence determines the embedded topological type, see Casas-Alvero \cite{ca}, Barucci et al. \cite{bdf} and Bodn\'ar and N\'emethi \cite{bn}. Thus a single distinguishing point as above recovers this type. The split convention matters here, since an upper triangular matrix whose adjoint is upper triangular is diagonal.
\section{Moments and Schur parameters}

We now work with adjoints. Take a unitary $U$ on $\mathbb C^k$ and a cyclic unit vector $v$, and let $P$ be the projection onto $\mathbb Cv$. Our scalar products are linear on the left. With $N\geq2$ consider
\[
 x_1=U/\sqrt2,\qquad x_2=(2P-1)U/\sqrt2,\qquad x_i=0\quad(i>2).
\]
The commutation tests of Lemma~\ref{walk} are necessary and sufficient here since $U=\sqrt2 x_1$ and $(2P-1)U=\sqrt2 x_2$. Distinct lines have commuting projections precisely when orthogonal. We impose the orthogonality condition at the gaps,
\[
 \mu_n=\langle U^n v,v\rangle=0\qquad(n\in G).
\]
This singles out a family of points on $X_S$. It excludes some periodic points where the lines coincide. Both $U$ and $P$ can be read from the coordinates since $2P-1=2x_2x_1^*$.

The spectral measure of $U$ at $v$ is a probability measure on the circle with $k$ distinct atoms. Conversely multiplication by the circle coordinate with vector $1$ realizes every such measure. We use the series
\[
 M(z)=\langle(1-zU)^{-1}v,v\rangle,\qquad B(z)=1-\frac1{M(z)}.
\]
We recall the elementary part of Schur theory needed here. See Simon \cite{simon} and, for finite measures in constrained algebras, Dritschel and Undrakh \cite{du}. Algebras of bounded analytic functions supported in a numerical semigroup appear in constrained interpolation, starting with the Neil algebra $\mathbb C+z^2H^\infty$ of Davidson, Paulsen, Raghupathi and Singh \cite{dprs}. The Arf condition will select those semigroups for which the Schur algorithm respects the support.

\begin{prop}\label{schur}
The cyclic unitary models of size $k$, up to unitary equivalence, correspond to the finite Blaschke products $B$ of degree $k$ with $B(0)=0$. They are parametrized by
\[
 B_j=z\,\frac{\gamma_j+B_{j+1}}{1+\bar\gamma_j B_{j+1}},\qquad
 B_k=\gamma_k z,\qquad B=B_1,
\]
where $1\leq j<k$, $|\gamma_j|<1$ and $|\gamma_k|=1$.
\end{prop}
\begin{proof}
For atoms $\lambda_l$ of masses $p_l$ we have
\[
 2M-1=\sum_l p_l\frac{1+\lambda_l z}{1-\lambda_l z}
      =\frac{1+B}{1-B}.
\]
The left side has positive real part in the disk and is imaginary on the circle away from its poles. Hence $B$ is rational inner of degree at most $k$, and equals $1$ at the $k$ poles. Conversely for a Blaschke product of degree $k$ the equation $B(\zeta)=1$ has $k$ simple solutions on the circle, since the argument increases strictly through $2\pi k$. Matching the poles gives masses $1/(\zeta B'(\zeta))>0$ at $\bar\zeta$. The difference of the $2$ rational functions then has no poles on the closed disk and has zero real part on the circle. Evaluation at $0$ gives equality and total mass $1$. Finally divide $B$ by $z$ and move its value at $0$ to $0$ by a disk automorphism. This lowers the degree by one and gives the stated recursion.
\end{proof}

We number the parameters from $1$. The coefficient of order $j$ in either $B$ or $M$ is
\[
 \gamma_j\prod_{l<j}(1-|\gamma_l|^2)
      +\text{a polynomial in the preceding parameters and their conjugates}.
\]
Indeed each earlier disk transformation contributes its derivative at $0$. Thus arbitrary sufficiently small jets of $B$ with zero constant term through degree $k-1$ can be prescribed in size $k$. The same holds for $M-1$.

\begin{thm}\label{gaptest}
For an Arf semigroup $S$ and a cyclic unitary model of size $k$, the moments vanish on $G$ precisely when the Schur parameters vanish on $G\cap[1,k]$. The equivalence also holds through any common truncation $n\leq k$. If the model satisfies the gap conditions, $k\geq m$. For $k>m$ the formula
\[
 B=z^m\frac{a+C}{1+\bar a C},\qquad |a|<1,
\]
gives a bijection with pairs consisting of $a$ and a model $C$ of size $k-m$ satisfying the gap conditions for $S_1$.
\end{thm}
\begin{proof}
A series $M$ with constant term $1$ is supported in $S$ precisely when $B$ is, by geometric expansion and additivity. This works modulo any power of $z$. The first $m-1$ coefficients vanish, giving zero parameters there. Termination before $m$ is impossible. At $k=m$ we have $B=\gamma_m z^m$.

Otherwise take $a=(B/z^m)(0)$. Support in $S$ amounts to support of $B/z^m$ in $S_1$. As $S_1$ is additive, the latter condition is preserved in both directions by the disk transformation
\[
 C=\frac{B/z^m-a}{1-\bar a B/z^m}.
\]
The remaining Schur parameters are those of $C$. Iteration proves the assertion, including its truncated version by stopping at the required order.
\end{proof}

In the case $\langle2,2l+1\rangle$ this step removes $2$ from the odd generator until we reach the smooth case. A scalar reduction of this kind occurs in the work of Nikolov and Pflug \cite{np} on generalized Neil parabolas.

For the converse there is a direct link between the graph of Lemma~\ref{path} and orthogonal polynomials. Here we also allow probability measures of infinite support, using their ordinary Schur algorithm, with the same indexing.

\begin{thm}\label{toeplitz}
For any numerical semigroup $S$, the largest possible set of nonzero Schur parameters of an infinite support probability measure with moments supported in $S$ is $\widehat S^+$. One measure with strictly positive continuous density attains all these positions simultaneously.
\end{thm}
\begin{proof}
Write $\mu_{-j}=\bar\mu_j$. The Toeplitz matrix $T_n=(\mu_{i-j})_{0\leq i,j\leq n}$ is positive definite. The parameter $\gamma_n$ vanishes precisely when
\[
 (T_n^{-1})_{0n}=0.
\]
Indeed orthogonalizing the last monomial against the preceding ones gives, up to complex conjugation, the last column of the inverse normalized by its last entry. The constant term vanishes precisely when the parameter vanishes, by the theorem of Geronimus in Simon \cite{simon}. The $2$ conventions for moments differ by conjugation and give the same zeros.

The matrix is block diagonal over the components of Lemma~\ref{path}. This proves the bound. For simultaneous attainment take the density
\[
 1-2\varepsilon\sum_{j\in S^+}2^{-j}\cos(j\theta),\qquad 0<\varepsilon<1/2,
\]
with respect to normalized Lebesgue measure. Now $T_n=1-H_n$ where $H_n$ has positive entries precisely on the edges, all remaining entries zero, and row sums less than $1$. In the series $\sum_{l\geq0}H_n^l$ an entry is positive precisely when a path exists. This proves the result.
\end{proof}

Thus one passage from moments to parameters already computes Arf closure for a suitable measure. The next question is what can be done by counting only dimensions and using only finite matrices.
\section{The possible matrix sizes}

Let us drop the Arf assumption on the numerical monoid $S$. We keep the moment conditions at \emph{all} its gaps, and ask which matrix sizes can occur. We require cyclicity, since otherwise we could always increase the size by taking a direct sum.

\begin{defn}
We denote by $E(S)$ the set consisting of $0$ and the dimensions of the cyclic unitary models $(U,v)$ satisfying
\[
 \langle U^n v,v\rangle=0
\]
for every $n\in\mathbb N-S$.
\end{defn}

In terms of probability measures on the circle, we are counting the atoms of the finitely supported measures satisfying these conditions.

\begin{prop}
The operation $E$ is increasing for inclusion and takes numerical monoids to numerical monoids. We have
\[
 S\subset E(S)\subset\widehat S
\]
for every numerical monoid $S$.
\end{prop}
\begin{proof}
Increasing $S$ removes conditions. To add $2$ sizes, rotate one of the corresponding measures so that the supports are disjoint, and take their average. The required moments still vanish. For $k\in S^+$ the uniform measure on the $k$-th roots of unity works, since every positive multiple of $k$ belongs to $S$. This gives the first inclusion. For the second, apply the Schur criterion to $\widehat S$. The last parameter has modulus $1$ and its position is the size of the model.
\end{proof}

The issue now is to make the first inclusion strict whenever $S$ fails the Arf condition. For this purpose we go back to the paths computing the Arf closure.

\begin{thm}\label{sizesclosure}
If $S\ne\widehat S$, then $\max(\widehat S-S)$ belongs to $E(S)$. In particular the iteration
\[
 S,\quad E(S),\quad E^2(S),\quad\ldots
\]
reaches $\widehat S$ in at most $\#(\widehat S-S)$ steps, and the fixed points of $E$ are precisely the numerical Arf monoids.
\end{thm}
\begin{proof}
Put $k=\max(\widehat S-S)$. On the vertices $0,\ldots,k$ join $i,j$ when $|i-j|\in S^+$. By the path criterion, $0,k$ belong to the same component. This component has strictly larger spectral radius than any other one. Indeed, translate another component by subtracting its smallest vertex. Its image is connected, contains $0$ and misses $k$. It is an induced subgraph, since we have preserved all distances. The assertion follows by Perron-Frobenius.

Thus the adjacency matrix $A$ has a simple largest eigenvalue $\rho>0$, with an eigenvector strictly positive on the component of $0$ and zero elsewhere. The Toeplitz matrix
\[
 K=1-\rho^{-1}A
\]
is positive of rank $k$. Write it as the Gram matrix of unit vectors $v_0,\ldots,v_k$ in $\mathbb C^k$. Their unique relation up to scalars involves both $v_0$ and $v_k$. Hence the first $k$ vectors and the last $k$ vectors are bases. By the Toeplitz property the map
\[
 Uv_i=v_{i+1}\qquad(0\leq i<k)
\]
is unitary, with cyclic vector $v_0$.

By construction the moments vanish at the gaps of $S$ up to $k$. In particular they vanish at the gaps of $\widehat S$ up to $k$. The truncated Schur criterion for $\widehat S$ gives vanishing of the corresponding parameters, and the algorithm ends at $k$. Thus the full criterion gives vanishing of the moments at \emph{every} gap of $\widehat S$. Above $k$ the gaps of the $2$ monoids coincide. This proves that $k\in E(S)$, and iteration now gives the result.
\end{proof}

One might expect many of the missing sizes to appear together. In fact the estimate in the theorem is sharp for arbitrarily long iterations.

\begin{prop}\label{slow}
For $m\geq3$ and $2\leq r\leq m$ put
\[
 S_r=\{0,m,m+1\}\cup\{m+r,m+r+1,\ldots\}.
\]
Then $\widehat S_r=S_2$ and $E(S_r)=S_{r-1}$ for $3\leq r\leq m$.
\end{prop}
\begin{proof}
These are monoids since $m+r\leq2m$. The Arf condition starting with $m,m+1$ forces all integers from $m$ on, and $S_2$ is Arf. By the theorem we gain the size $m+r-1$.

Suppose that we gain a size $m+d$ with $2\leq d\leq r-2$. Since the first $m-1$ moments vanish, we have
\[
 B=z^m f,\qquad f=P/Q,
\]
with $f$ a finite Blaschke product of degree $d$, where $P,Q$ have degree at most $d$ and $Q(0)=1$. Below degree $2m$ the coefficients of $M-1=B+B^2+\ldots$ are those of $B$. The gaps $m+2,\ldots,m+r-1$ therefore give
\[
 f(z)=a+bz+O(z^r).
\]
But $P-(a+bz)Q$ has degree at most $d+1<r$ and vanishes to order at least $r$. Thus $f=a+bz$, contradicting $d\geq2$.
\end{proof}

In particular $S_m$ takes exactly $m-2$ steps. Even for plane branches there is no uniform bound. Indeed, the value monoid of $(t^m,t^{m+1})$ is contained in $S_m$ and has the same Arf closure. By monotonicity it takes at least $m-2$ steps as well.

The bound of Theorem~\ref{sizesclosure} is attained in these examples, but the iteration is often faster. The proof of Proposition~\ref{slow} shows more generally that if $m+2,\ldots,m+r-1$ are gaps of $S$ below $2m$, then no size $m+d$ with $2\leq d\leq r-2$ occurs. At the next value $d=r-1$ the same argument leaves $f=a+bz+cz^r/Q$, and the remaining gaps become conditions on $Q$. This can be solved in the simplest case.

\begin{prop}\label{fourfive}
For $S=\langle4,5\rangle$ we have $E(S)=\langle4,5,7\rangle=\widehat S-\{6\}$. Thus the iteration reaches $\widehat S$ in $2$ steps, while $\#(\widehat S-S)=3$.
\end{prop}
\begin{proof}
Here $\widehat S=\{0\}\cup[4,\infty)$ and $\widehat S-S=\{6,7,11\}$. The size $6$ is excluded by the argument above, with $m=4$ and $r=4$. For the size $7$ consider
\[
 f=\frac{8z^3+12z^2+10z+3}{3z^3+10z^2+12z+8},\qquad B=z^4f.
\]
The denominator is $(z+2)(3z^2+4z+4)$, with roots of moduli $2$ and $2/\sqrt3$, and the numerator is its reversal. Thus $f$ is a Blaschke product of degree $3$, and $B$ is one of degree $7$ with $B(0)=0$. With $Q$ the denominator divided by $8$ we have
\[
 f=\frac38+\frac{11}{16}\,z-\frac{33}{128}\cdot\frac{z^4}{Q}.
\]
Since $B^2=O(z^8)$, the coefficients of $M=1/(1-B)$ at $1,2,3,6,7$ vanish. At $11$ the coefficient is $f_7+2f_0f_3+2f_1f_2=f_7$. This is a multiple of the coefficient of $z^3$ in $1/Q$, which is $-3/8+2(3/2)(5/4)-27/8=0$. By Proposition~\ref{schur} we obtain a cyclic model of size $7$, so $7\in E(S)$, and then $11=4+7\in E(S)$.
\end{proof}

The model is real, its $7$ atoms being the solutions of $B(\zeta)=1$, and the program \texttt{sizes.py} checks its moments exactly. We do not know the answer in general.

\begin{question}
Is there a combinatorial description of $E(S)$ for every numerical semigroup $S$, for instance in terms of the graph of Lemma~\ref{path}?
\end{question}
\section{Spheres of measures}

We return to an Arf semigroup $S$. There is more information in the cyclic models than their dimensions. We can put all the models of size at most $k$ together by taking the weak topology on their spectral measures. This allows atoms to merge or disappear as their masses tend to zero. Write $Y_k(S)$ for this compact space with the gap conditions imposed. For $S=\mathbb N_0$ it is the ordinary space of formal barycenters of the circle, studied in particular by Kallel and Karoui \cite{kk}.

\begin{thm}\label{weights}
Let $r=\#(S^+\cap[1,k])$. Then $Y_k(S)$ is empty for $r=0$, and otherwise we have an equivariant homeomorphism
\[
 Y_k(S)\simeq\{w\in\mathbb C^r\mid \sum_j|w_j|^2=1\},
 \qquad \lambda\cdot w=(\lambda^{s_j}w_j)_{1\leq j\leq r},
\]
where the action on measures rotates the circle. The smaller spaces in this filtration are the initial coordinate spheres.
\end{thm}
\begin{proof}
Put $a_j=\gamma_{s_j}$. Use closed disks for $a_1,\ldots,a_{r-1}$ and a circle for $a_r$, ignoring all parameters after the first one of modulus $1$. By Theorem~\ref{gaptest} this gives all the measures in question, with precisely the indicated identifications. It is continuous since the moments are polynomials in the parameters and their conjugates, including at a termination, where the corresponding disk map becomes constant. Convergence of all moments on the circle implies weak convergence.

Now put
\[
 w_j=a_j\prod_{l<j}\sqrt{1-|a_l|^2}.
\]
The squared moduli sum to $1$ by telescoping. The parameters can be recovered successively by division until termination, so this gives the same compact quotient. Rotation through $\lambda$ replaces $B(z)$ by $B(\lambda z)$, and the recursion replaces $\gamma_j$ by $\lambda^j\gamma_j$. This proves all assertions.
\end{proof}

The branch multiplicities are the waiting times between successive appearances of new coordinates, starting at size $0$. The ordinary dimensions of these spheres alone, given for all $k$, recover the sequence. Much more can be read from a single equivariant space.

\begin{prop}
The action on $Y_k(S)$ determines $S\cap[0,k]$. For $k>m$ with $r\geq2$, the blowup of Theorem~\ref{gaptest} is given off the first coordinate circle by
\[
 (w_1,\ldots,w_r)\to
 \frac{(w_2,\ldots,w_r)}{\sqrt{1-|w_1|^2}}.
\]
The new weights are $s_2-m,\ldots,s_r-m$, with the common weight $m$ removed from the original tail action.
\end{prop}
\begin{proof}
The fixed set of the $d$-th roots of unity is the sphere on the coordinates whose weights are divisible by $d$. Its dimension, with the value $-1$ for the empty set, gives their number. Descending from $k$ to $1$, subtract the counts already obtained for proper multiples. This determines all weights. The formula for the blowup follows by deleting the first parameter. Rotating before applying this map contributes the extra scalar $\lambda^m$ to the action on its target.
\end{proof}

For the branch with multiplicities $4,2,2,1,\ldots$ the first $4$ nonempty stages where the space changes are
\[
 \begin{array}{|c|c|l|}
 \hline
 k&Y_k(S)&\text{weights}\\ \hline
 4&S^1&4\\
 6&S^3&4,6\\
 8&S^5&4,6,8\\
 9&S^7&4,6,8,9\\ \hline
 \end{array}
\]
At size $9$ the first blowup gives a sphere of dimension $5$ with weights $2,4,5$. The next gives a sphere of dimension $3$ with weights $2,3$, and the last gives a circle of weight $1$. These operations are defined away from the successive termination circles.

\section{One point and all distances}

We now require a single point for which all the permitted crossings hold and every forbidden positive distance actually gives a failure of commutation. This is stronger than asking for different points to witness different failures.

\begin{defn}
A cyclic unitary model has exact support $S$ if
\[
 \langle U^n v,v\rangle\ne0\quad\Longleftrightarrow\quad n\in S
\]
for every $n\geq0$. Write $\kappa(S)$ for the least size of such a model.
\end{defn}

If $G\ne\emptyset$, exact support excludes $|\mu_n|=1$ for $n>0$. Indeed this would make $U^n v$ proportional to $v$ and repeat any gap indefinitely. Thus for $P=vv^*$ we have
\[
 [P,U^n P U^{-n}]\ne0\quad\Longleftrightarrow\quad n\in S^+
 \qquad(n>0).
\]
Conversely this test excludes coincident lines, since every positive multiple of a period would commute. Hence it gives exact support. In the smooth case $\kappa=1$, while the commutator test needs size $2$. Take $2$ atoms of different masses with quotient of infinite order.

Here and below $\langle E\rangle$ denotes the additive monoid generated by $E$. Define
\[
 H_r=\{0\}\cup\bigcup_{j=1}^r
       \big(s_j+\langle m_0,\ldots,m_{j-1}\rangle\big).
\]
The following test uses just the initial part of the resolution.

\begin{thm}\label{exact}
At size $s_r$ every model satisfying the gap conditions has moment support contained in $H_r$, and a single model attains $H_r$. In particular
\[
 \kappa(S)=\min\{s_r\mid H_r=S\}\leq c+1.
\]
It suffices to compare the sets through $c+m-1$.
\end{thm}
\begin{proof}
Use the recursion of Theorem~\ref{gaptest} backwards, starting with the terminal product $z^{m_{r-1}}$. If the tail moment support is bounded by an additive monoid $H$, its Blaschke series has support in $H^+$. Inserting a preceding block of length $l$ puts the new Blaschke support in $l+H$. Thus the moment support is bounded by
\[
 \langle l+H\rangle=\{0\}\cup(l+\langle l,H\rangle).
\]
Start with $H=\{0\}$ before inserting the terminal block, then use $l=m_{r-1},\ldots,m_0$. Expanding the formula gives sums $\sum_{i=0}^{j-1}p_i m_i$ with $p_i\geq1$ and $1\leq j\leq r$, besides $0$. This gives exactly $H_r$ as upper bound.

To attain the bound take terminal phase $1$ and every earlier allowed parameter equal to $i/\pi$. First calculate with an indeterminate $X$, using $-X$ for its conjugate. Each insertion then has the form
\[
 B=z^l\frac{X+C}{1-XC}.
\]
Every coefficient of $B$ and of $1/(1-B)$ belongs to $\mathbb N_0[X]$. If $C$ has positive support $E$, the series $(X+C)/(1-XC)$ has support precisely $\langle E\rangle$, which is also the support of $1/(1-C)$. Thus all the preceding support bounds are attained. Evaluation at the transcendental number $i/\pi$ kills no nonzero polynomial and gives the required conjugations.

By Theorem~\ref{gaptest} these are the only candidate sizes. At $s_r=c+1$ the final increment is $1$, so $H_r$ contains the entire tail and every earlier $s_j$. The finite comparison follows since $m\in H_r$ and a block of $m$ consecutive values from $c$ on suffices.
\end{proof}

The upper bound is attained for $S=\{0,m,m+1,\ldots\}$ with $m\geq2$. There is also a sharp lower bound in terms of the conductor.

\begin{prop}\label{lower}
If $c\geq3$, then $2\kappa(S)\geq c+5$. Equality holds precisely for the branch $(t^3,t^4)$ and for the branches
\[
 (t^m,t^{m+2})
\]
with odd $m\geq3$.
\end{prop}
\begin{proof}
For a finite set $E$ of positive integers of greatest common divisor $1$, let $L>b$ be its $2$ largest elements. If $\min E=l\geq2$, the Arf closure of $\langle E\rangle$ has conductor at most $L+b-3$. Indeed its multiplicity is $l$, since the ordinary semigroup starting at $l$ contains $E$. Its first translated tail contains
\[
 E'=\{l\}\cup\{e-l\mid e\in E,\ e>l\}.
\]
If $1\in E'$ the conductor is $l\leq L+b-3$. Otherwise the largest $2$ elements $L',b'$ of $E'$ satisfy $L'<L$ and $L'+b'+l\leq L+b$. Induction now proves the bound, since the conductor is $l$ plus the conductor of the tail.

Take $E=\{s_1,\ldots,s_r\}$ with $L=s_r=\kappa(S)$. Its greatest common divisor is $1$ by the formula for $H_r$, and $S$ contains the Arf closure of $\langle E\rangle$. If $1\in E'$ then $c=m$ and $L\geq m+1$, which suffices since $c\geq3$. Otherwise if $L\geq2m$ we have $L'\leq L-m$, $b'\leq L-m-1$, giving $c\leq2L-m-4$. If $L<2m$ we have $L'=m$, $b'=L-m$, giving $c\leq m+L-3\leq2L-5$.

For the indicated branches the first blowup is $(t^m,t^2)$. Its multiplicities are $(m-1)/2$ copies of $2$ followed by $1$'s, by successive subtraction. Thus $S=\{0\}\cup(m+\langle2,m\rangle)$, with $c=2m-1$. We have $H_1=m\mathbb N_0$ and $H_2=S$, giving $\kappa=m+2$. For $(t^3,t^4)$ we have $S=\{0,3,4,\ldots\}$ and $\kappa=4$.

Conversely, suppose that equality holds. If $1\in E'$, then $2L=m+5$ and $L\geq m+1$ force $m=3$ and $L=4$, so $S=\{0,3,4,\ldots\}$. If $L\geq2m$, then $c\leq2L-m-4<2L-5$. If $L<2m$, equality forces $L=m+2=s_2$, and then $S=H_2=\{0\}\cup(m+\langle2,m\rangle)$. This is numerical only for odd $m$.
\end{proof}

For comparison the following values can be checked by the finite test. The last displayed element in the first column is the conductor, with all larger integers understood.
\[
 \begin{array}{|c|r|r|r|}
 \hline
 S\cap[0,c]&c&\kappa&\tau\\ \hline
 0&0&1&4\\
 0,3&3&4&8\\
 0,3,5&5&5&10\\
 0,4,7&7&8&14\\
 0,4,6,8&8&9&14\\
 0,4,6,8,10,12&12&13&18\\ \hline
 \end{array}
\]
The program \texttt{checks.py} checks the recursion for all $63$ Arf semigroups of conductor at most $12$. It also compares the supports with direct expansions through degree $32$ at rational parameters. The program \texttt{schur.py} redoes the calculation with the formal parameter $X$, exactly in $\mathbb N_0[X]$, and \texttt{semigroups.py} checks Proposition~\ref{lower}, including the equality cases, for all $643$ Arf semigroups of conductor at most $24$. The argument with $i/\pi$ is what gives simultaneous attainment in every degree.

The occurrence of $i/\pi$ raises a question about the ground field. Could restricting the unitary to a real orthogonal matrix increase the least size? The positivity argument for the formal parameter no longer applies directly, since the parameter and its conjugate must now agree.

\begin{thm}\label{real}
For every numerical Arf semigroup $S$ there is a real orthogonal matrix with a real cyclic unit vector having exact support $S$ in size $\kappa(S)$.
\end{thm}
\begin{proof}
The smooth case is immediate. Otherwise let $\kappa(S)=s_r$, so $r\geq2$, and write $d_i=m_{i-1}$ for $1\leq i\leq r$. The $d_i$ decrease weakly since $m_i\in S_{i+1}$. In fact $d_{r-1}>d_r$. Equality would make the last translate in $H_r$ redundant, contradicting minimality.

Take real parameters $a_1,\ldots,a_{r-1}$ and last phase $1$. In the expansion of a positive moment of order $n$, each term is indexed by a list $p_1,\ldots,p_r$ of integers positive up to a cutoff and zero thereafter, with
\[
 \sum_{i=1}^r p_i d_i=n.
\]
Indeed $p_1$ is the power in the expansion of $1/(1-B)$, and $p_{i+1}$ is the power of the next Blaschke product selected at stage $i$. The contribution of a list is the product over $i<r$ of
\[
 [X^{p_{i+1}}]\left(\frac{a_i+X}{1+a_i X}\right)^{p_i}.
\]
For $p_i>0$ this has degree $p_i+p_{i+1}$ in $a_i$, with leading coefficient
\[
 (-1)^{p_{i+1}}\binom{p_i+p_{i+1}-1}{p_{i+1}},
\]
obtained by taking $a_i^{p_i}$ in the numerator. For $p_i=0$ the factor is $1$.

$2$ different lists cannot have the same leading exponent vector. Their difference would be a multiple of $(1,-1,1,\ldots)$, whereas $d_1-d_2+d_3-\ldots$ is strictly positive by the decrease and the strict last drop. Hence the lexicographically largest leading term survives. There is a list for every $n\in H_r^+$ by the description in Theorem~\ref{exact}. Taking algebraically independent real parameters in $(0,1)$, for instance $e^{-\sqrt p}$ for distinct primes $p$, makes all these moments nonzero simultaneously.

The resulting measure is invariant under conjugation by uniqueness of its moments. On its space of functions the antilinear involution $f(z)\to\overline{f(\bar z)}$ commutes with multiplication by $z$ and fixes the constant vector. Taking an orthonormal basis of the real fixed space proves the assertion.
\end{proof}

There is a direct way to see the successive multiplicities in any of these exact models of a singular branch. Write $P_j=U^jPU^{-j}$. Starting with $s_0=0$ we have
\[
 m_i=\min\{h>0\mid [P_{-s_i},P_h]\ne0\},\qquad s_{i+1}=s_i+m_i.
\]
Indeed the commutator is nonzero precisely when $s_i+h\in S$. Thus the whole sequence can be read by moving one end of the commutator along the same unitary orbit. We next ask what happens when we actually remove these dimensions from the representation.
\section{Blowups as full corners}

The scalar Schur calculation has a version inside a universal $C^*$-algebra. Here the projection need no longer have rank one. This point is important since the operation will work simultaneously in representations of all dimensions.

\begin{defn}
Write $Q(S)$ for the universal $C^*$-algebra generated by a unitary $U$ and a projection $P$ subject to
\[
 PU^nP=0\qquad(n\in G).
\]
For $|a|<1$ let $Q(S,a)$ be the quotient obtained by imposing $PU^mP=aP$.
\end{defn}

Existence follows from the uniform bounds on the generators. The point with first coordinates $U/\sqrt2$ and $(2P-1)U/\sqrt2$ and zeros elsewhere satisfies the sphere relations, since translates at the gaps are orthogonal. These coordinates generate $Q(S)$, giving surjections
\[
 C(X_S)\longrightarrow Q(S)\longrightarrow Q(S,a).
\]
We will use the notation $M_j(A)$ for matrices over $A$. Recall that a projection is full if the closed ideal it generates is the entire algebra.

\begin{thm}\label{corner}
Let $S$ be Arf, and let $W,Q$ be the generators of $Q(S_1)$, with $W$ unitary. For $|a|<1$ and $p=diag(Q,\ldots,Q,1)$, with $m$ copies of $Q$, we have
\[
 Q(S,a)\simeq pM_{m+1}(Q(S_1))p.
\]
The projection $h=1-\sum_{j=0}^{m-1}U^jPU^{-j}$ corresponds to the last diagonal block. It is full and $hQ(S,a)h\simeq Q(S_1)$.
\end{thm}
\begin{proof}
We first do the calculation in a representation. Write $E=PH$. The subspaces $U^j E$, $0\leq j<m$, are mutually orthogonal since the differences $1,\ldots,m-1$ are gaps. Identify each with $E$ by the indicated power of $U$, and write $K=hH$. On
\[
 H=E^{\oplus m}\oplus K
\]
the unitary shifts the first $m-1$ copies forward. From the last copy and $K$ onto the first copy and $K$ it is a unitary block
\[
 \begin{pmatrix} a&b\\ c&D\end{pmatrix}.
\]
Put $\rho=\sqrt{1-|a|^2}$. Then $J=c/\rho$ and $L=b^*/\rho$ are isometries from $E$ into $K$. Unitarity gives $DL=-\bar a J$, and $D$ maps $(LE)^\perp$ unitarily onto $(JE)^\perp$. Consequently
\[
 W=D+(1+\bar a)JL^*,\qquad Q=JJ^*
\]
give a unitary and a projection on $K$, with $WL=J$. The inverse construction identifies $E$ with $QK$ by $J$ and uses the block
\[
 \begin{pmatrix}
 a&\rho J^*W\\
 \rho J&(1-(1+\bar a)Q)W
 \end{pmatrix}.
\]
This is unitary by the same orthogonal decompositions.

We check all gap relations. Use formal power series on $E$ and put
\[
 M=1+\sum_{n\geq1}PU^nP|_E z^n,\qquad
 H_1=\sum_{n\geq1}J^*W^nJ z^n.
\]
Eliminating the $K$ component in the resolvent, or summing the paths up to their first return to $E$, gives
\[
 1-M^{-1}=z^m\big(a+z b(1-zD)^{-1}c\big).
\]
Indeed each return first makes $m-1$ shifts, then either returns immediately or spends some time in $K$. Concatenating the returns sums the geometric series for $M$. With $Y=zJ^*W(1-zD)^{-1}J$, the resolvent identity for $D=W-(1+\bar a)JJ^*W$ gives
\[
 Y=H_1-(1+\bar a)H_1Y.
\]
Thus
\[
 1-M^{-1}
 =z^m\left(a+(1-|a|^2)H_1(1+(1+\bar a)H_1)^{-1}\right).
\]
The expression in parentheses is an invertible change of series around its constant term $a$. Since $S$ and $S_1$ are additive, the left side is supported in $S$ precisely when $M$ is, and the expression in parentheses is supported in $S_1$ precisely when $H_1$ is. Only products of coefficients are used, so commutativity is unnecessary. Hence the relations left on $K$ are exactly $QW^nQ=0$ at the gaps of $S_1$.

For clarity we implement the $2$ constructions in the universal algebras. In $Q(S,a)$ the isometries from the first block are the partial isometries
\[
 J=hU^mP/\rho,\qquad L=hU^*P/\rho,
 \qquad D=hUh.
\]
The formulas above give a homomorphism from $Q(S_1)$ to the corner with unit $h$. In the other direction the displayed unitary block over $Q(S_1)$ uses $J$ equal to the inclusion of the $Q$ block, represented by $Q$, and $P$ the first diagonal block. It gives a homomorphism to $pM_{m+1}(Q(S_1))p$.

To extend the first map to this matrix corner, put $V_j=U^jP J^*$ for $0\leq j<m$ and $V_m=h$. Send a block $(d_{ij})$ to $\sum_{ij}V_i d_{ij} V_j^*$, with the entries first mapped into the $h$ corner. The initial projections are $Q,\ldots,Q,h$ in that corner, and the final projections are orthogonal with sum $1$. Thus this is a homomorphism. The inverse block formulas recover $U,P$ in one composition and $W,Q$ and each connecting block in the other. Thus the $2$ homomorphisms are inverse to each other on generators, hence isomorphisms. Finally all the final projections belong to the ideal generated by $h$, proving fullness.
\end{proof}

The program \texttt{corners.py} applies the inverse construction $3$ times to a random unitary and a projection of rank $2$, reaching $S=\{0,4,6,8,9,\ldots\}$. It checks the gap relations, the first return, the forward formulas, fullness, and the return identity with $2\times2$ coefficients.

In finite dimensions the operation removes $m$ times the rank of $P$. The restriction $|a|<1$ keeps the connecting isometry available. For $|a|=1$ the first $m$ blocks close up on themselves.

\begin{prop}
Both $Q(S)$ and $Q(S,a)$ are residually finite dimensional.
\end{prop}
\begin{proof}
Fix a representation, a vector and a finite list of words in $U,U^*,P$. Keep the finite set of intermediate vectors in these calculations. Choose a finite dimensional subspace $E_0\subset PH$ containing their $P$ components. Since $E_0\subset PH$, the projection $P'$ onto $E_0$ satisfies $P'\xi=P'P\xi=P\xi$ for every retained vector $\xi$, so it acts correctly on the list.

Prescribe $U$ on the sources of all required forward steps and the targets of the backward steps. Prescribe it also on $U^jE_0$ for $0\leq j<l$, where $l$ is the maximum of $G\cup\{m\}$. This is an isometry on a finite dimensional span. Take a finite dimensional space containing this span, its image and all the retained vectors, and extend the isometry there to a unitary. All the compressed powers through order $l$ on $E_0$ are unchanged. Thus the new matrices satisfy the relations and reproduce the word calculations. Testing norms proves the result.
\end{proof}

The condition on $PU^mP$ in Theorem~\ref{corner} specifies a scalar first return. For an arbitrary first return $A=PU^mP|_E$, which is a contraction, the scalar block with entries $a,\rho,\rho,-\bar a$ should be replaced by the Halmos dilation
\[
 \begin{pmatrix}A&D_{A^*}\\ D_A&-A^*\end{pmatrix},\qquad D_A=(1-A^*A)^{1/2},
\]
as in the operator Schur algorithm and its choice sequences, see Constantinescu \cite{con}. The connecting map $J$ then becomes a partial isometry on the closure of $D_AE$. This suggests the following question.

\begin{question}
Is $Q(S)$ a full corner of a matrix algebra over an algebra generated by $Q(S_1)$ and a contraction, glued along the defect space of the first return? In particular, what is the analogue of Theorem~\ref{corner} for the quotient where $1-A^*A$ is invertible in $PQ(S)P$?
\end{question}

We turn instead to the full sphere, where even the orthogonality at a gap can be relaxed to commutation.
\section{Residual finite dimensionality}

We now ask whether finite dimensional $*$-representations separate the elements of the full $C^*$-algebra $C(X_S)$. To apply the height calculation, we first need a unitary playing the role of the invertible coordinate.

\begin{lem}\label{polar}
In any representation on a separable Hilbert space we can write
\[
 x_i=a_i U,\qquad \sum_i a_i a_i^*=1,
\]
where $U$ is unitary and $A=C^*(1,a_1,\ldots,a_N)$ is commutative. With $T(b)=UbU^*$ we have $[A,T^d(A)]=0$ for every $d\in G$.
\end{lem}
\begin{proof}
The $x_i x_j^*$ commute among themselves, by the exchanges at height $0$, and so do the $x_i^*x_j$. In the respective joint spectral representations, the matrices
\[
 (x_i x_j^*)_{ij},\qquad (x_i^*x_j)_{ij}
\]
have positive scalar fibers of trace $1$. Thus for $t=\sum_i u_i x_i$, almost every $u\in\mathbb C^N$ makes both $tt^*$ and $t^*t$ injective. Indeed, at each fiber the exceptional coefficients form a proper linear subspace. Apply Fubini with scalar spectral measures having the same null sets as the corresponding spectral projections, available by separability.

The polar part $U$ of such a $t$ is unitary. By approximating $(s+1/n)^{-1/2}$ uniformly within $1/n$ on $[0,\|t\|^2]$ by polynomials $q_n$, we obtain
\[
 U=\lim_n q_n(tt^*)t
\]
in the strong $*$ topology, with uniformly bounded approximants. Hence $a_i=x_iU^*$ belongs to the commutative von Neumann algebra generated by the $x_j x_l^*$.

For $d\in G$ use the crossing at distance $d$ from Lemma~\ref{walk}. Put $cU,c'U$ on the $2$ marked upward steps, with $c,c'$ among the $a_i,a_i^*$, and $U,U^*$ on the remaining steps according to their signs. These substitutions are legitimate by replacing each $U$ by its approximant. The upward substitutions are then alternating polynomials beginning and ending with an upward step, and likewise for the downward ones. Products converge strongly on bounded sets. Moving the powers of $U$ to the right gives $[c,T^d(c')]=0$ after a common translation.
\end{proof}

We first treat the case $G=\{1,\ldots,m-1\}$. Here any $m$ consecutive translates of $A$ commute. We can retain this property when passing to finite dimension.

\begin{prop}\label{windows}
If $S=\{0,m,m+1,\ldots\}$, then $C(X_S)$ is residually finite dimensional.
\end{prop}
\begin{proof}
To compute the norm of a $*$-polynomial it suffices to test on unit vectors in cyclic representations. Use Lemma~\ref{polar} and approximate the family $(a_i)$ in norm by a simple function on its joint spectrum, taking values on the classical complex unit sphere. Write its coordinates as
\[
 a_i'=\sum_{j=1}^q \lambda_{ij}P_j,
\]
with $P_j$ a partition of unity by spectral projections. The projections $T^h(P_j)$ for $0\leq h<m$ commute, by the spectral theorem. In particular $a_i'U$ still satisfy the sphere relations by Lemma~\ref{walk}.

For each word $w$ of length $m$ on the $q$ letters form the subspace
\[
 H_w=\left(\prod_{h=0}^{m-1} T^h(P_{w_{h+1}})\right)H.
\]
These spaces give an orthogonal decomposition. For each word $v$ of length $m-1$ we have a unitary map
\[
 U:\bigoplus_j H_{vj}\to\bigoplus_j H_{jv},
\]
since conjugation shifts the first $m-1$ positions to the last $m-1$. For $m=1$ the word $v$ is empty.

Expand the test polynomial into words in $P_j,U,U^*$ and retain all intermediate vectors obtained in applying these words to the chosen vector. In each $H_w$ keep the span of their components, and add auxiliary dimensions to give all resulting spaces $K_w$ the same finite dimension. We regard each retained vector as a vector in $\bigoplus_w K_w$.

For each required operation $U\xi=\eta$, including the reversed operations for $U^*$, prescribe the map
\[
 \bigoplus_j \xi_{vj}\to\bigoplus_j\eta_{jv}.
\]
For fixed $v$ this is an isometry on the prescribed span, since the original $U$ does exactly this. The block sums have equal dimensions, so we can extend to a unitary between them. Taking all $v$ gives a unitary $V$.

Let $Q_j$ project onto the words starting with $j$. The block rule implies successively that $V^h Q_j V^{-h}$ projects onto the words with letter $j$ in position $h+1$ for $0\leq h<m$. Thus the matrices
\[
 \left(\sum_j \lambda_{ij}Q_j\right)V
\]
give a point of $X_S$ by Lemma~\ref{walk}. The discretized calculation on the chosen vector is reproduced exactly, proving the assertion by norm approximation.
\end{proof}

For the converse we will see the first blowup inside the original sphere. Put
\[
 p=x_1 x_1^*,\qquad
 \Phi(b)=\sum_i x_i b x_i^*,\qquad
 \Psi(b)=\sum_i x_i^* b x_i.
\]
For $0\leq h<m$ put $p_h=\Phi^h(p)$, and for $-m\leq h<0$ put $p_h=\Psi^{-h}(p)$. These are positive contractions. Write $u_h=e^{2\pi i p_h}$.

\begin{prop}\label{heightgroup}
The $2m$ unitaries $u_h$ generate the full group $C^*$-algebra on these generators with the relations
\[
 u_h u_l=u_l u_h\qquad (|h-l|\in G)
\]
as the only defining relations.
\end{prop}
\begin{proof}
In Lemma~\ref{polar} we have $p_h=T^h(p)$ throughout the indicated range. Indeed $\Phi(b)=\sum_i a_i T(b)a_i^*$ equals $T(b)$ if $T(b)$ commutes with $A$, and $\Psi(b)=T^{-1}(\sum_i a_i^* b a_i)$ equals $T^{-1}(b)$ if $b$ commutes with $A$. The distances $1,\ldots,m-1$ are gaps. This gives the formula by induction in both directions, proving the stated commutations.

Conversely, take arbitrary unitaries satisfying these commutations on a Hilbert space $H$. Write them as $e^{2\pi i R_h}$ using Borel arguments with $0\leq R_h\leq 1$, preserving all the indicated commutations. Put $R_h=0$ at the other heights. On $l^2(\mathbb Z,H)$ use $(U\xi)_h=\xi_{h+1}$ and diagonal coefficients with fibers
\[
 (a_1,a_2,\ldots)_h=(\sqrt{R_h},\sqrt{1-R_h},0,\ldots).
\]
By Lemma~\ref{walk} the operators $a_iU$ represent the sphere. The same induction gives $p_h=T^h(p)$, so the fiber at $0$ of each $u_h$ is exactly the prescribed unitary. This realizes every representation of the full group algebra on a reducing subspace for the $u_h$.
\end{proof}

Put $S'=(S-\{0\})-m$ and $m'=\min(S'-\{0\})$. For $0\leq j<m$ consider the $2$ generators at $j-m,j$. Each pair generates $C^*(F_2)$. For $i<j$ the cross distances between the corresponding pairs are
\[
 j-i,\qquad m-(j-i),\qquad m+(j-i).
\]
The first $2$ are gaps. Thus the pairs commute precisely when $j-i$ is a gap of $S'$, by Proposition~\ref{heightgroup}. In particular the first $m'$ pairs generate $C^*(F_2^{m'})$, where the power denotes a direct product. Indeed $m'\leq m$ since $2m\in S$, and any representation of these pairs extends by putting the other unitaries equal to $1$.

\begin{thm}\label{rfdsphere}
For $N\geq2$, the algebra $C(X_S)$ is residually finite dimensional precisely when $m'=1$, that is, when the branch is smooth after at most one blowup.
\end{thm}
\begin{proof}
For $m'=1$ we have $S'=\mathbb N_0$ and Proposition~\ref{windows} applies. For $m'\geq2$ the $4$ heights $-m,1-m,0,1$ give a copy of
\[
 C^*(F_2\times F_2)=C^*(F_2)\otimes_{max}C^*(F_2).
\]
Its finite dimensional representations factor through the minimal tensor product. Indeed, decomposing the first copy into matrix blocks puts the second in the respective multiplicity spaces. The quotient map to that tensor product has nonzero kernel by the Kirchberg equivalence in Ozawa \cite{ozawa} and the negative solution of the Connes embedding problem by Ji et al.\ \cite{mip}. See also Lin \cite{lin}. Every element of this kernel therefore vanishes under all finite dimensional representations of the containing algebra.
\end{proof}

The negative solution of the Connes embedding problem cannot be avoided by this method. If $C(X_S)$ were residually finite dimensional for one $S$ with $m'\geq2$, so would be its subalgebra $C^*(F_2\times F_2)$, and this would imply Kirchberg's conjecture, see Fritz, Netzer and Thom \cite{fnt}.

There is a subtlety here. In the case $m'\geq2$, what happens if we test only polynomials? Write $\mathcal P(X_S)$ for the $*$-algebra generated by the coordinates \emph{inside} $C(X_S)$. Thus we have already divided out any relations holding in all bounded representations.

\begin{thm}\label{dense}
For every numerical Arf semigroup $S$, the finite dimensional $*$-representations of $C(X_S)$ separate the elements of $\mathcal P(X_S)$.
\end{thm}
\begin{proof}
Suppose a polynomial survives in a cyclic representation. Use Lemma~\ref{polar} and discretize the coefficients $a_i$ as in Proposition~\ref{windows}, closely enough for the polynomial to survive. Write it as a sum
\[
 \sum_l B_l U^l
\]
using Lemma~\ref{walk}. Some coefficient $B_l$ is nonzero. Its factors involve only the translates of the partition $P_1,\ldots,P_q$ on a finite interval $I$ of heights. Enlarge $I$ to contain all heights used by the polynomial, including $0$.

On $I$ take the group with generators $g_h$ of order $q$, imposing commutation for differences in $G$. For $w=e^{2\pi i/q}$ the prescription
\[
 g_h\to\sum_{j=1}^q w^j T^h(P_j)
\]
defines a unitary representation. Fourier inversion expresses the projections as polynomials in the generators, so our coefficient is the image of a nonzero group ring element. This graph product of cyclic groups is residually finite by Berlai and Ferov \cite{bf}. Take a finite quotient injective on the finite support of the element, and use its regular representation. Fourier inversion now gives partitions on a common finite dimensional space, commuting for differences in $G$, with the chosen coefficient still nonzero.

Repeat these partitions periodically, with a period larger than the length of $I$ plus $\max(G\cup\{0\})$, and larger than the spread of the final displacements $l$. Fill unused positions by a scalar partition. On the cyclic sum of the spaces use the shift and the diagonal coefficients formed from the partitions with the same sphere values as before. Lemma~\ref{walk} applies, since distinct copies of $I$ are separated by more than any gap, also across the end of the cycle, and the remaining positions carry scalars. In the block row at $0$ distinct displacements give distinct columns. Thus the chosen nonzero coefficient survives.
\end{proof}

Consequently, when a second singular point occurs, the ideal invisible to finite matrices is nonzero and has zero intersection with the coordinate polynomials. This last assertion concerns the concrete polynomial algebra. Injectivity of the abstract algebra defined by the word relations into this algebra is a separate question. A natural approach would combine a normal form for the word relations with the model on $l^2(\mathbb Z,H)$ from Proposition~\ref{heightgroup}, using a graph product over $\mathbb Z$ of commutative sphere algebras, with edges at the distances in $L$, in the sense of Caspers and Fima \cite{cf}.

\begin{question}
Is the $*$-algebra defined by the sphere equations and the word relations of $X_S$ isomorphic to $\mathcal P(X_S)$?
\end{question}
\section{Blowing up a curve ring}

We can use the unitary matrices before passing to the semigroup. To see the point, dividing an ideal by a parameter gives a vector space of series. In forming the blowup we must also take products of these series. We will obtain all the products by using a single automorphism of the disk.

Let $R$ be the complete local ring of a reduced singular complex curve, with maximal ideal $J$. Write its normalization and conductor as
\[
 L=\prod_{i=1}^r\mathbb C[[z_i]],\qquad
 F=\{f\in L\mid fL\subset R\}=\prod_{i=1}^r z_i^{c_i}\mathbb C[[z_i]].
\]
We have $c_i\geq1$, since a factor with $c_i=0$ would give an idempotent splitting off a smooth branch. We use $v$ for the vector of orders of an element having all components nonzero, called a regular element.

Take a regular $x\in J$ with $\alpha=v(x)\leq c$, componentwise. Taking roots of units in the individual parameters, we can assume that $x_i=z_i^{\alpha_i}$. Put
\[
 I=R\cap xL,\qquad V=I/x,\qquad H=F/x.
\]
Thus $R\subset V\subset L$ and $H$ is an ideal of $L$ contained in $V$. When $\alpha_i$ is the smallest positive order on branch $i$ for every $i$, we have $I=J$. A generic linear combination of generators of $J$ realizes these minima simultaneously. In this case $\mathbb C[V]=R[J/x]$ is the blowup ring, as in Maugeri and Zito \cite{mz}. For the computation of Arf closures from a parametrization, see also Arslan and \c{S}ahin \cite{as}.

On each branch take a cyclic unitary matrix with unit vector, moment series $M_i$ and Blaschke product $B_i=1-1/M_i$. Write $B=(B_i)$. Thus $B\in I$ amounts to $M-1\in I$, by the $2$ identities
\[
 B=(M-1)/M,\qquad M-1=B/(1-B).
\]
These are finite linear conditions on moments, since $F\subset I$. Already for one nonmonomial branch they can allow nonzero moments at gaps of $v(R^{Arf})$. We use the topology of coefficientwise convergence throughout.

\begin{thm}\label{mobiusspan}
Fix $0<|b|<1$ and put $\phi_b(w)=(w-b)/(1-\bar b w)$. We have
\[
 \mathbb C[V]=
 \overline{span}_{\mathbb C}\{\phi_b(B/x)\mid B\in I,\ \deg B_i=c_i+1\},
\]
where the operation on the right is performed on each branch separately.
\end{thm}
\begin{proof}
Put $d_i=c_i-\alpha_i$ and $Q=L/H$. The algebra $\mathbb C[V]$ is closed since it contains $H$. For $g=B/x$ the components of $g$ are Blaschke products with $|g_i(0)|\leq1$. Thus $1-\bar b g$ is invertible in $L$, and its inverse modulo $H$ is a polynomial in its image in $Q$, by finite dimensionality. This proves one inclusion.

Conversely, fix $g\in V$. For small complex $t$ we can prescribe
\[
 B\equiv t x g\pmod F,\qquad \deg B_i=c_i+1.
\]
Indeed the jets through order $c_i-1$ are small and have constant term zero. The Schur recursion realizes them, leaving the last disk parameter and the terminal phase free. Such a $B$ belongs to $I$. Thus modulo $H$ the span on the right contains
\[
 \phi_b(tg)=-b+(1-|b|^2)\sum_{j\geq1}\bar b^{j-1}t^j g^j.
\]
Taking Taylor coefficients in this finite dimensional space gives every power of $g$. Polarizing gives every product of elements of $V$.

It remains to recover $H$ itself. Consider a linear functional depending on finitely many coefficients and vanishing on all the indicated families. On branch $i$ we can vary
\[
 B_i=z_i^{c_i}\frac{a+\xi z_i}{1+\bar a\xi z_i},
 \qquad |a|<1,\quad |\xi|=1,
\]
keeping the other components fixed in their conductor ideals. Suppose the last index used on this branch is $n>d_i$. For $d_i>0$ the coefficient of $\xi^{n-d_i}$ in $[z_i^n]\phi_b(B_i/x_i)$ is
\[
 (1-|b|^2)(1-|a|^2)(-\bar a)^{n-d_i-1}.
\]
Indeed only the linear term in $B_i/x_i$ contributes. Earlier indices have smaller degree in $\xi$. Taking $a\ne0$ gives a contradiction. For $d_i=0$ take $a=0$ and use the nonzero coefficient of $\xi^n$ in $[z_i^n]\phi_b(\xi z_i)$. Finally varying $a$ rules out index $d_i$ itself, since the coefficient there is $(1-|b|^2)a$ for $d_i>0$ and $\phi_b(a)$ for $d_i=0$.

Thus every such functional kills $H$. Applying ordinary linear algebra to every finite truncation proves that the closed span contains $H$, as desired.
\end{proof}

The division by $x$ and the disk automorphism each have a role here. If we leave them both out we can recover the original ring. In fact we can prescribe exactly how many families are needed as algebra generators.

\begin{thm}\label{generate}
Let $e=\dim_{\mathbb C}J/J^2$. There are $e$ families of cyclic unitary models, each of sizes $c_i+1$, such that the corresponding series
\[
 M^{(1)}-1,\ldots,M^{(e)}-1
\]
generate $R$ as a complete local $\mathbb C$-algebra. No smaller number of elements of $J$ suffices.
\end{thm}
\begin{proof}
First the closed linear span of the families $B\in J$ of these degrees is $J$. Modulo $F$ this follows by prescribing small jets as in Theorem~\ref{mobiusspan}. To see that the closed span contains $F$, fix the components on the other branches in the conductor and use on branch $i$ the family
\[
 z_i^{c_i}\frac{a+\xi z_i}{1+\bar a\xi z_i}.
\]
The term of order $c_i+l$ for $l>0$ has coefficient $(1-|a|^2)(-\bar a)^{l-1}\xi^l$. Taking its Fourier coefficient in $\xi$, for $0<|a|<1$, gives a nonzero multiple of the corresponding monomial supported on branch $i$. Averaging in $\xi$ and varying $a$ gives the monomial of order $c_i$ as well.

Since $J^2$ contains $F^2$, the quotient by $J^2$ is determined by finitely many coefficients. We may therefore choose $e$ of the families giving a basis modulo $J^2$. The corresponding $M-1=B/(1-B)$ give the same basis. Their products of degree $l$ span $J^l/J^{l+1}$, so successive subtraction and completeness give the generation assertion. The converse follows by passing to $J/J^2$.
\end{proof}

In particular a singular plane branch admits a choice of $2$ generators of its completed ring which are rational series of this special form. The choice of the series uses the ring, including its coefficient conditions. Knowing just the possible matrix sizes for the semigroup gives the much coarser multiplicity sequence.

Recall that $R$ is Arf when $(R\cap xL)/x$ is a ring for every regular $x\in R$. For units this holds automatically. The size of our matrices can be fixed once and for all, even when testing the other orders.

\begin{thm}\label{mobiusarf}
For every $\alpha\in v(J)$ with $\alpha\leq c$ choose one $x$ of order $\alpha$, using parameters adapted to $x$. Then $R$ is Arf precisely when
\[
 B\in I\quad\Longrightarrow\quad x\phi_b(B/x)\in I
\]
for the families of Theorem~\ref{mobiusspan}, with the same $b$ for all orders. Finitely many such families suffice.
\end{thm}
\begin{proof}
By Theorem~\ref{mobiusspan} the test says exactly that $\mathbb C[V]\subset V$. If $V$ is a ring and $v(y)=v(x)$ with $y\in R$, then $y/x$ is a unit of $V$, by the same inversion argument modulo $H$. Thus $I/y=V$. Orders exceeding $c_i$ can be reduced to $c_i$ by replacing that component of $x$ by $z_i^{c_i}$. The conductor permits this change, and the corresponding component of $(R\cap xL)/x$ is an independent full power series ring both before and after the change.

For a finite test put $n=\dim Q$. If $n\leq1$ there is nothing to check. Otherwise take lifts $g$ of a basis of $V/H$ and of its pairwise sums. For each of these use $n-1$ distinct small nonzero values of $t$ in the jet construction above. In $Q$ multiply $\phi_b(tg)$ by $\det(1-\bar b t L_g)$, with $L_g$ multiplication by $g$. By the adjugate formula we get a polynomial of degree at most $n$. Modulo the subspace $V/H$ it has a double zero at $0$. Passing the tests forces this polynomial to vanish in the quotient. The quadratic coefficient then gives $g^2\in V$, and taking differences gives all the required products.
\end{proof}

For instance take $R=\mathbb C[[z^4,z^6+z^7]]$ with conductor $16$, and $x=z^4$. At size $17$ choose $B\equiv t(z^6+z^7)$ modulo $z^{16}$ for small $t\ne0$. Then
\[
 [z^9]\,x\phi_b(B/x)=2(1-|b|^2)\bar b t^2.
\]
Every element of $R$ has coefficient zero at this index, as seen by expanding the monomials through degree $9$. Subtracting a linear combination of $z^4,z^6+z^7,z^8$ leaves order $9$, precisely one of the values missed by taking the Arf closure of the value semigroup.

\section{Multiplicity trees}

We now ask how to recognize the branches which stay together during the blowups. Already $2$ smooth branches can have arbitrarily large contact. Their individual spheres are always the same, so we need relations between their matrix points.

Use the multiplicity tree $T$ of a reduced curve, rooted at depth $0$. On branch $i$ let $m_{ih}$ be the multiplicity at depth $h$, extended by $1$'s, and put
\[
 s_i(h)=\sum_{l<h}m_{il},\qquad S_i=\{s_i(h)\mid h\geq0\}.
\]
Write $q_{ij}$ for the number of common nodes of branches $i,j$. Thus they are together exactly at depths $h<q_{ij}$. By Barucci, D'Anna and Fr\"oberg \cite{bdf}, the tree is preserved by Arf closure. We use their description by sums over rooted subtrees to give a concrete representative.

\begin{defn}
Let $A_T\subset L$ consist of the elements $f$ supported on the respective $S_i$ and satisfying
\[
 [z_i^{s_i(h)}]f_i=[z_j^{s_j(h)}]f_j
\]
whenever the branches $i,j$ pass through the same node at depth $h$.
\end{defn}

In particular the constant term is common to all the branches. This construction selects a ring from the multiplicity tree, which can have several analytically different representatives.

\begin{prop}\label{treering}
Let $T'$ denote the forest obtained by removing the root, with $A_{T'}$ the product of the rings of its trees. Then
\[
 A_T=\mathbb C1+Z A_{T'},\qquad Z=(z_i^{m_{i0}}),
\]
and $A_T$ is an Arf ring with multiplicity tree $T$ and blowup $A_{T'}$.
\end{prop}
\begin{proof}
The formula follows by shifting the indices by one. We need $Z\in A_{T'}$. By the subtree rule of \cite{bdf}, the root multiplicity vector is a sum of the vectors of a finite rooted subtree with the root itself omitted. On each remaining path this sum takes an initial segment. As long as $2$ paths have not split in the forest, they either stop together or both continue, since they pass through the same nodes. The coefficient $1$ of $Z_i$ sits at the first node of path $i$ outside the subtree, so this node is shared as long as the paths are tied. Thus the monomials of $Z$ have the required ranks and equal coefficients wherever tied.

Starting with the separate smooth tails, we see inductively that $A_T$ is a ring. Its maximal ideal is $ZA_{T'}$, and division by $Z$ gives its blowup. For any regular nonunit $x=Zy$ we have
\[
 (A_T\cap xL)/x=(A_{T'}\cap yL)/y.
\]
This proves the Arf assertion by induction as well. The successive divisions and splittings give the prescribed tree.
\end{proof}

Consider families of cyclic unitary matrices, one on each branch, with $M\in A_T$. These are coupled by equalities of ordinary scalar moments. Since $B=1-1/M$, this amounts to $B\in ZA_{T'}$. When the degrees exceed $m_{i0}$, write $a_i=(B_i/z_i^{m_{i0}})(0)$. The vector $a$ is constant on each child of the root. Hence
\[
 C_i=\frac{B_i/z_i^{m_{i0}}-a_i}{1-\bar a_i B_i/z_i^{m_{i0}}}
\]
belongs, as a vector, to the product of the child maximal ideals. The inverse formula allows an arbitrary disk parameter on each child. This is the Schur operation on the whole tree.

\begin{thm}\label{treerecovery}
For each $i$ choose $b_i\geq1$ such that branch $i$ is separate and smooth at depth $b_i$. In sizes
\[
 k_i=s_i(b_i)+1
\]
the preceding Schur construction with algebraically independent real parameters, for instance $e^{-\sqrt p}$ for distinct primes $p$, determines the multiplicity tree from the moments through order $k_i-1$ on each branch.
\end{thm}
\begin{proof}
Start at depth $b_i$ with $B_{i,b_i}=z_i$. Give each nonroot node of the truncated tree its own parameter in $(0,1)$, denoted $a_{ih}$ on branch $i$ at depth $h$. The parameters $e^{-\sqrt p}$ are algebraically independent by the Lindemann-Weierstrass theorem, since the numbers $\sqrt p$ are linearly independent over $\mathbb Q$. Work backwards by
\[
 B_{i,h-1}=z_i^{m_{i,h-1}}\frac{a_{ih}+B_{ih}}{1+\bar a_{ih} B_{ih}}.
\]
This gives degree $k_i$ at the root and $M\in A_T$ by the preceding calculation.

For $1\leq h\leq b_i$ the moment of order $s_i(h)$ is affine in $a_{ih}$ with coefficient
\[
 \prod_{l=1}^{h-1}(1-|a_{il}|^2).
\]
Indeed each earlier disk transformation contributes its derivative at zero, and $1/(1-B)$ contributes derivative $1$. All other terms use only earlier parameters. Thus these moments are nonzero polynomials with rational coefficients in the parameters, and they do not vanish at algebraically independent values. Their indices, together with $0$, recover the initial segment of $S_i$, followed by all integers since the branch is smooth there.

At matching ranks the moments of branches $i,j$ agree for $h<q_{ij}$. At $h=q_{ij}$ the branches pass through different nodes, so the difference of the $2$ moments is affine in $a_{iq_{ij}}$ with nonzero slope, and $a_{iq_{ij}}$ does not occur on branch $j$. This difference is therefore a nonzero polynomial, and the first unequal rank gives $q_{ij}$. The common nodes at every depth and the successive differences of the indices now recover $T$.
\end{proof}

For plane curves we therefore recover all pairwise intersection numbers, by the formula of Max Noether recalled by Barucci et al. \cite{bdf},
\[
 I_{ij}=\sum_{h<q_{ij}}m_{ih}m_{jh}.
\]
For example, the branches $y=0$ and $y=x^q$ have $q$ common nodes. Their moments coincide through order $q-1$ and generically differ at order $q$, in matrices of size $q+1$. The restriction to plane curves in the intersection formula is essential, as the space curve examples of \cite{bdf} show.

A small singular example explains why we used ranks in the definition of $A_T$. Take the cusp $(t^2,t^3)$ together with its tangent line $(u,0)$. Their first transforms $(t^2,t)$ and $(u,0)$ are smooth and transverse, so they have $2$ common nodes. The multiplicity tree is as follows, with the multiplicities of the cusp and of the line written at the common nodes:
\[
\begin{tikzpicture}[scale=0.9]
\fill[magenta] (0,0) circle (3pt); \node[right] at (0.2,0) {$(2,1)$};
\fill[magenta] (0,-1) circle (3pt); \node[right] at (0.2,-1) {$(1,1)$};
\draw[magenta,thick] (0,0)--(0,-1);
\fill[blue] (-1,-2) circle (3pt); \fill[blue] (1,-2) circle (3pt);
\fill[blue] (-1.5,-3) circle (3pt); \fill[blue] (1.5,-3) circle (3pt);
\draw[blue,thick] (0,-1)--(-1,-2)--(-1.5,-3); \draw[blue,thick] (0,-1)--(1,-2)--(1.5,-3);
\draw[blue,thick,dotted] (-1.5,-3)--(-1.8,-3.6); \draw[blue,thick,dotted] (1.5,-3)--(1.8,-3.6);
\node[left] at (-1.2,-2) {$1$}; \node[right] at (1.2,-2) {$1$};
\node[left] at (-1.7,-3) {$1$}; \node[right] at (1.7,-3) {$1$};
\node[left] at (-2.2,-1.5) {cusp}; \node[right] at (2.2,-1.5) {line};
\end{tikzpicture}
\]
The magenta nodes are common to both branches, and the blue ones carry the separate smooth tails. Here the ring selected by the tree is
\[
 A_T=\{(f,g)\mid f_0=g_0,\ f_1=0,\ f_2=g_1\},
\]
where subscripts denote coefficients. In sizes $4,3$ the first common disk parameter $a$ gives
\[
 \mu_{1,2}=\mu_{2,1}=a.
\]
At the next rank the parameters $b,d$ are independent and we obtain
\[
 \mu_{1,3}=(1-|a|^2)b,\qquad
 \mu_{2,2}=a^2+(1-|a|^2)d.
\]
The first unequal rank is generically $2$, giving $I_{12}=2\cdot1+1\cdot1=3$. Equating coefficients at the same exponent on both branches would miss the common parameter $a$.

The tree construction used a particular representative. In Theorem~\ref{mobiusspan} the parameter on each branch could instead be adapted to a given element of the actual ring. A change of parameter in an arbitrary formal branch need not preserve rationality of the series. We say that the blowups of a branch $R$ are realized by the Schur recursion in a parameter $z$ when each successive blowup $R_i$ contains $z^{m_i}$. This is what the Schur step of Theorem~\ref{gaptest} needs at every stage, with $x=z^{m_i}$ in Theorem~\ref{mobiusspan}.

\begin{prop}\label{realize}
If the blowups of a branch $R$ are realized by the Schur recursion in a parameter $z$, then $R^{Arf}=\mathbb C[[z^S]]$, where $S=v(R^{Arf})$. For an Arf branch the converse holds.
\end{prop}
\begin{proof}
Arf closure commutes with blowing up, so $z^{m_i}\in R_i\subset R_i^{Arf}=(R^{Arf})_i$. An Arf ring $A$ with an element $x$ of least positive order satisfies $A=\mathbb C+xA_1$, where $A_1$ is its blowup. Applying this at every stage with $x=z^{m_i}$ gives
\[
 R^{Arf}=\mathbb C+z^{m_0}\big(\mathbb C+z^{m_1}(\mathbb C+\ldots)\big),
\]
where the iteration stops at a smooth stage $\mathbb C[[z]]$. Thus $R^{Arf}=\mathbb C[[z^S]]$. Conversely the blowups of $\mathbb C[[z^S]]$ are the rings $\mathbb C[[z^{S_i}]]$, which contain $z^{m_i}$.
\end{proof}

With several branches the same argument, together with Proposition~\ref{treering}, shows that realizability forces $R^{Arf}=A_T$ in suitable parameters. The branch at the start of the paper is not realizable in any parameter. Applying $A=\mathbb C+xA_1$ to the successive coordinates of Section~1 gives
\[
 R^{Arf}=span\{1,t^4,t^6+t^7\}+t^8\mathbb C[[t]].
\]
For a parameter $s=t+c_2t^2+\ldots$ the condition $s^4\in R^{Arf}$ forces $c_2=0$, by the coefficient of $t^5$. The condition $s^6\in R^{Arf}$ forces $6c_2=1$, by comparing the coefficients of $t^6$ and $t^7$.

On the other hand the ring itself need not be monomial. For $R=\mathbb C[[t^3,t^7+t^8]]$ we have $t^3\in R_1=\mathbb C[[t^3,t^4+t^5]]$ and $R_2=\mathbb C[[t]]$, so all blowups are realized in $t$. However $R$ is not $\mathbb C[[s^3,s^7]]$ for any parameter $s$. Indeed the elements of $R$ have no terms in $t^4,t^5$, and equal coefficients at $t^7,t^8$. Thus $s^3\in R$ forces $s=t+O(t^4)$, and then $s^7$ has coefficients $1$ and $0$ at $t^7$ and $t^8$. The program \texttt{curves.py} checks these computations. This leaves the following question.

\begin{question}
Is the condition $R^{Arf}=A_T$ in suitable parameters also sufficient for realizability? More generally, for which reduced curve rings can one choose parameters once on the normalization so that consecutive blowups and splittings are all realized by the finite Schur recursion on the same initial family of models?
\end{question}

\end{document}